\documentclass[11pt,a4paper]{article}

\usepackage[hmargin=1in,vmargin=.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,needspace}
\usepackage[section]{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cross-Characteristic Dyadic Clique Merging: Subexponential Bounds for Composite-Modulus Matching-Vector Families and Restricted Set Systems},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={matching-vector families, restricted intersections, additive energy, matrix rank, composite moduli},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\paperpart}[1]{\smallskip\noindent\emph{#1}\enspace}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=3pt}
\title{Cross-Characteristic Dyadic Clique Merging\\[.35em]
\large Subexponential Bounds for Composite-Modulus Matching-Vector Families\\
and Restricted Set Systems}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}. ORCID \href{https://orcid.org/0009-0009-2486-2485}{0009-0009-2486-2485}.}
\and Peiwei Wu\thanks{ORCID \href{https://orcid.org/0009-0008-3096-1669}{0009-0008-3096-1669}.}}
\date{Revised December 7, 2026}

\begin{document}
\maketitle

\begin{abstract}
In a matching-vector family modulo \(6\), every off-diagonal inner product divisible by \(3\) is odd. We use this observation to prove that an unrestricted family in dimension \(d\) has size at most \(2^{O(\sqrt{d\log(2+d)})}\). The same bound holds modulo twice any fixed odd prime power. More generally, consider two matrices over different fields, each with nonzero diagonal, whose off-diagonal supports are disjoint. The rank of the first matrix bounds the additive energies of the rows of the second. The proof orders the terms in a collision so that two shorter lists can be interleaved using only forward entries of the first matrix. On the resulting ordered list, a triangular system determines the signed multiplicity of each label. The estimate also applies to canonical families modulo a product of two primes, to restricted intersections of pairs of set families, and to the factorization rank of co-diagonal matrices.
\end{abstract}

{\small\noindent\textit{Keywords.} Matching-vector families, additive energy, modular intersections, matrix rank.\par
\par}

\section{Introduction}\label{sec:intro}

Let \(M_{ij}=\langle u_i,v_j\rangle\), where \(u_1,\ldots,u_K\) and \(v_1,\ldots,v_K\) are vectors in \((\Z/m\Z)^d\). They form a \emph{matching-vector family} if \(M_{ii}=0\) and \(M_{ij}\ne0\) whenever \(i\ne j\). In an \(S\)-matching family all off-diagonal entries lie in a specified set \(S\subseteq(\Z/m\Z)\setminus\{0\}\). We call the family \emph{unrestricted} when every nonzero residue is allowed.

How large can \(K\) be at \(m=6\)? Grolmusz constructed set systems whose incidence vectors give families of size \(\exp(\Omega((\log d)^2/\log\log d))\), even with \(S=\{1,3,4\}\)~\cite{Grolmusz2000}. His construction uses low-degree representations of the Boolean OR function modulo a composite integer~\cite{BBR1994}. For a fixed prime power the polynomial method gives an upper bound polynomial in \(d\). The relevant intersection theorems go back to Frankl and Wilson~\cite{FranklWilson1981} and are developed in~\cite{BabaiFrankl1992,BFKS2001}. For matching vectors over a prime power, a proof based on a sketch of Sivakanth Gopi appears in~\cite[\S2.4, Theorem~21]{ADLOS2025}.

For arbitrary families and each fixed modulus \(m\), Bhowmick, Dvir, and Lovett proved \(K\le 2^{O_m(d/\log d)}\) assuming polynomial Freiman--Ruzsa over \((\Z/m\Z)^d\)~\cite{BDL2014}. The bounded-torsion theorem of Gowers, Green, Manners, and Tao supplies that hypothesis~\cite{GGMT2026}. In Claims~6.5--6.6 of the preprint version of~\cite{BDL2014}, they pass to a subfamily as the rank drops. Aggarwal, Dutta, Li, Obremski, and Saraogi~\cite{ADLOS2025} used collisions between sums of matching vectors to bound the size of restricted families. For \(3\)-restricted families, Aggarwal and Obremski obtained \(2^{O_m(\sqrt{d\log d})}\) for each fixed \(m\)~\cite{AggarwalObremski2026}. Saraogi obtained \(2^{O(\sqrt{d\log d\log m})}\) for \(2\le m\le\sqrt d\)~\cite{Saraogi2026}. In both statements the three permitted residues include the diagonal zero. Already the canonical set \(\{1,3,4\}\) modulo \(6\) gives four residues when zero is counted.

Return to the unrestricted family modulo \(6\). Its inner-product table gives two indicator matrices,
\[
 U_{ij}=1-(M_{ij}\bmod 3)^2\quad\text{over }\F_3,\qquad
 Z_{ij}=1-(M_{ij}\bmod 2)\quad\text{over }\F_2.
\]
Both have diagonal entries \(1\). If an off-diagonal entry of \(U\) survives, then \(M_{ij}=3\bmod 6\), so the corresponding entry of \(Z\) vanishes. This holds for all five nonzero residues. The ternary matrix has rank at most \(1+\binom{d+1}{2}\). The binary rows lie in a translate of a subspace of dimension at most \(d\). We will show that these two facts force \(\log K=O(\sqrt{d\log(2+d)})\). For modulus \(2p^e\), a binomial coefficient detects divisibility by \(p^e\), and the same parity argument applies. The dependence on \(p^e\), including growing prime powers, is given in Theorem~\ref{thm:mvf}.

\subsection{An energy estimate over two fields}

Over a single field, the entrywise product of two such matrices is an invertible diagonal matrix, so \(K\) is at most the product of their ranks. When the characteristics differ, we use the nonzero entries of \(U\) to select tuples, then read the resulting additive relations in \(Z\). The order of the two indices matters here. We use the ordinary rank of \(U\) even when \(U_{ij}\ne0\) and \(U_{ji}=0\).

We write \(\log=\log_2\) and \(\N=\{0,1,\ldots\}\). Let \(I\) be a finite nonempty label set of size \(K\). A logarithmic size bound extends to the empty family by writing \(\log\max\{1,K\}\). For a map \(z:I\to G\) into an abelian group, write
\[
 \begin{split}
 E_k(z)&=\#\{(x,y)\in I^k\times I^k:\ \textstyle\sum_j z_{x_j}=\sum_j z_{y_j}\},\\
 S_k(z)&=\{\textstyle\sum_j z_{x_j}:x\in I^k\}.
 \end{split}
\]
Repeated values of \(z\) retain their labels. Given \(R\subseteq I^2\), let \(Q_k(z,R)\) count those collisions with \((y_j,x_j)\in R\) for each \(j\). For \(t\ge1\) set
\[
 B_t(h)=(2t-1)!!\, h^{\binom{2t}{2}},\qquad
 (2t-1)!!=1\cdot3\cdots(2t-1).
\]

\begin{theorem}[Two-field energy and size bounds]\label{thm:master}
Let \(F,D\) be fields, \(U\in F^{I\times I}\), and \(Z\in D^{I\times I}\). Suppose both diagonals are nonzero and the off-diagonal supports are disjoint. Write \(h=\rank_F U\), let \(z_i\) be row \(i\) of \(Z\), and let \(\delta_i\) be the \(i\)-th standard basis vector of \(D^I\). Let \(t\) be a power of two and \(1\le k\le t\).
\begin{enumerate}
\item The energies satisfy
\begin{align}
 K^{t-k}E_k(z)&\le h^{\binom{2t}{2}}E_t(\delta),\label{eq:energy}\\
 K^k\le Q_k(z,\supp U)&\le E_k(z)\le B_t(h)K^k.\label{eq:moment}
\end{align}
Equality in \eqref{eq:energy} is attained at \(h=1\) and \(k=t\) by the all-ones matrix \(U\) and \(z_i=\delta_i\).
\item Suppose \(z_i=c-\phi(w_i)\), where \(c\in D^I\), \(w_i\in H\), and \(\phi:H\to D^I\) is a homomorphism of additive groups. Then
\begin{equation}
 K^k\le |S_k(w)|B_t(h).\label{eq:affine}
\end{equation}
For finite \(H\), put \(A=\log|H|\) and \(L=\log(h+1)\). Then
\begin{equation}
 (\log K)^2\le 9\max\{A,L\}\,L.\label{eq:nine}
\end{equation}
\item If \(D\) is finite, then \(K^k\le |D|^{\rank_D Z}B_t(h)\), and \eqref{eq:nine} holds with \(A=(\rank_D Z)\log|D|\). If \(F\) is also finite, the two bounds obtained by exchanging \(U\) and \(Z\) may be minimized.
\end{enumerate}
\end{theorem}

Translating all rows preserves collisions between equal-length sums. Part~\textup{(ii)} therefore lets us use a space of size \(2^d\) for the binary rows in the modulo-six example. Another consequence is useful when a comparison matrix is prescribed. If \(T,C\in D^{I\times I}\) agree wherever \(U\) is nonzero off the diagonal, and \(T_{ii}\ne C_{ii}\) for every \(i\), take \(Z=T-C\). Part~\textup{(iii)} gives \(K^k\le |D|^{\rank_D T+\rank_D C} B_t(h)\) for finite \(D\).

\section{From collisions to ordered cliques}\label{sec:merge}

The first step takes place inside one fibre of an additive sum. We want to impose several nonvanishing conditions on a pair of tuples and still retain a controlled fraction of the fibre. The product of the tests records all of them in a single matrix.

\begin{lemma}[Rank and support on a fibre]\label{lem:diag}
Let \(M\) be an \(N\times N\) matrix over a field, of rank \(R\), with nonzero diagonal and \(e\) nonzero entries. Then \(N^2\le Re\).

Let \(\mathcal A,C,\mathcal T\) be finite sets, \(v:\mathcal A\to G\) any map, and suppose that over a common field we have, for each \(c\in C\),
\[
 H_c(a,b)=\sum_{\tau\in\mathcal T}l_{a,c,\tau}w_{b,c,\tau},\qquad H_c(a,a)\ne0.
\]
The number of pairs \((a,b)\) with \(v(a)=v(b)\) is at most \(|\mathcal T|^{|C|}\) times the number of such pairs with \(H_c(a,b)\ne0\) for every \(c\in C\).
\end{lemma}

\begin{proof}
For \(N>0\), give the indices of \(M\) a uniformly random ordering. Keep \(i\) if it comes first in the support of row \(i\). If two retained indices satisfy \(M_{ij}\ne0\) and \(i\ne j\), then \(i\) precedes \(j\). Thus the retained principal submatrix, in the chosen order, is upper triangular with nonzero diagonal. Its size is at most \(R\). With \(s_i\) the number of nonzeros in row \(i\), taking expectations and applying Cauchy--Schwarz gives
\[
 R\ge\sum_i\frac1{s_i}\ge\frac{N^2}{\sum_i s_i}=\frac{N^2}{e}.
\]
The empty matrix satisfies the inequality as well.

On each nonempty fibre \(v^{-1}(g)\), take the matrix with entries \(\prod_{c\in C}H_c(a,b)\). Expanding the product gives a factorization through \(\mathcal T^C\). Its diagonal is nonzero and its support consists exactly of the pairs passing every test. Apply the first assertion on each fibre and sum.
\end{proof}

There is also a tensor-power proof starting from the rank--sparsity inequality \(N^2\le4Re\) of Golovnev, Regev, and Weinstein~\cite{GRW2017}. Applied to \(M^{\otimes s}\), it gives \(N^{2s}\le4R^se^s\). Taking \(s\)-th roots and letting \(s\) grow removes the factor \(4\). The formalization uses the same amplification on Cartesian powers of the fibres.

\subsection{Interleaving the leaves}

Consider two ordered pairs \(a=(a_1,a_2)\), \(b=(b_1,b_2)\) whose forward entries in \(U\) are nonzero. To use Lemma~\ref{lem:diag}, every cross-test must remain nonzero when \(b=a\). Concatenation would ask for \(U(a_2,b_1)\), which becomes the reverse entry \(U(a_2,a_1)\). Interleaving places \(b_1\) before \(a_2\), so the same comparison asks for \(U(b_1,a_2)\). On the diagonal this is the forward entry already supplied by \(a\). The other cross-tests on the diagonal are either loops or forward entries. Figure~\ref{fig:merge} shows the change in direction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=.88cm,>=Stealth,font=\small,
 leaf/.style={draw=black!55,rounded corners=2pt,minimum width=.75cm,minimum height=.46cm,inner sep=2pt}]
\node[anchor=east] at (-.65,1) {Concatenation};
\node[anchor=east] at (-.65,0) {Interleaving};
\node[leaf] (p1) at (0,1) {\(a_1\)};
\node[leaf] (p2) at (1.25,1) {\(a_2\)};
\node[leaf] (p3) at (2.5,1) {\(b_1\)};
\node[leaf] (p4) at (3.75,1) {\(b_2\)};
\node[leaf] (s1) at (0,0) {\(a_1\)};
\node[leaf] (s2) at (1.25,0) {\(b_1\)};
\node[leaf] (s3) at (2.5,0) {\(a_2\)};
\node[leaf] (s4) at (3.75,0) {\(b_2\)};
\draw[->,thick] (p2)--(p3);
\draw[->,thick] (s2)--(s3);
\node[anchor=west,font=\footnotesize] at (4.45,1.68) {Middle test at \(b=a\)};
\node[anchor=west] at (4.45,1) {\(U(a_2,a_1)\)};
\node[anchor=west] at (4.45,0) {\(U(a_1,a_2)\)};
\end{tikzpicture}
\caption{The middle edge when two ordered pairs are joined. The hypothesis on \(a\) supplies the entry in the second row.}\label{fig:merge}
\end{figure}

Let \(T_n\) be the leaves of a complete binary tree of height \(n\), so \(T_0\) is a singleton and \(T_{n+1}\) consists of a left and a right copy of \(T_n\). Write \(\mathrm L\alpha,\mathrm R\alpha\) for these copies of a leaf. Give the sole leaf in \(T_0\) sign \(+1\). At each step keep the signs on the left copy and reverse them on the right. Denote the resulting sign of \(\alpha\in T_n\) by \(\varepsilon_n(\alpha)\in\{+1,-1\}\). For an abelian-group-valued map \(f\) on \(T_n\), write
\(\operatorname{alt}_n(f)=\sum_{\alpha\in T_n}\varepsilon_n(\alpha)f(\alpha)\).
The position \(\kappa_n:T_n\to\{0,\ldots,2^n-1\}\) is defined by
\[
 \kappa_0=0,\qquad \kappa_{n+1}(\mathrm L\alpha)=2\kappa_n(\alpha),\qquad
 \kappa_{n+1}(\mathrm R\alpha)=2\kappa_n(\alpha)+1.
\]
Even and odd positions show inductively that \(\kappa_n\) is a bijection.

An \emph{ordered clique} of length \(2^m\) is a labelling \(\gamma:T_m\to I\) such that
\(U_{\gamma(\alpha),\gamma(\beta)}\ne0\) whenever \(\kappa_m(\alpha)\le\kappa_m(\beta)\).
Let \(\mathcal W_m\) be the set of these labellings and put \(v_m(\gamma)=\operatorname{alt}_m(z\circ\gamma)\).
For \(n,m\ge0\) write
\[
 Z_{\ord}(n,m)=
 \#\{f:T_n\to\mathcal W_m:\operatorname{alt}_n(v_m\circ f)=0\}.
\]
The outer tree indexes the blocks still to be joined. The inner tree preserves every position already assigned to an ordered clique.

\begin{lemma}[Merging blocks in an equal-sum fibre]\label{lem:merge}
If \(U\) has nonzero diagonal and rank \(h\), then
\[
 Z_{\ord}(n+1,m)\le h^{\,2^n(2^m)^2}Z_{\ord}(n,m+1).
\]
\end{lemma}

\begin{proof}
Write \(U_{ij}=\sum_{\tau=1}^h x_{i\tau}y_{j\tau}\). The two halves of an outer labelling are maps \(a,b:T_n\to\mathcal W_m\), and its alternating sum is zero exactly when \(v(a)=v(b)\), where \(v(a)=\operatorname{alt}_n(v_m\circ a)\). For each \(i\in T_n\) and \(\alpha,\beta\in T_m\), test the entry
\[
 H_{i,\alpha,\beta}(a,b)=
 \begin{cases}
 U_{a(i)(\alpha),\,b(i)(\beta)}, & \kappa_m(\alpha)\le\kappa_m(\beta),\\
 U_{b(i)(\beta),\,a(i)(\alpha)}, & \kappa_m(\alpha)>\kappa_m(\beta).
 \end{cases}
\]
When \(b=a\), both branches point forward in \(a(i)\). Each test has rank at most \(h\) as a matrix in \((a,b)\). In the second branch the \(y\)-factor belongs to \(a\) and the \(x\)-factor to \(b\). There are \(2^n(2^m)^2\) tests, so Lemma~\ref{lem:diag} gives the required power of \(h\).

For a pair passing every test, join \(a(i)\) on the left to \(b(i)\) on the right for each \(i\). Within each old block the order is preserved. Between blocks, \(2\kappa_m(\alpha)<2\kappa_m(\beta)+1\) holds precisely in the first branch. Thus the joined labelling lies in \(\mathcal W_{m+1}\) and its value is \(v_m(a(i))-v_m(b(i))\). The outer alternating sum is \(v(a)-v(b)=0\). Restricting each new block to its two subtrees recovers \(a,b\), so distinct surviving pairs are counted separately by \(Z_{\ord}(n,m+1)\).
\end{proof}

\begin{lemma}[The last surviving label]\label{lem:terminal}
Assume the two-field hypotheses of Theorem~\ref{thm:master}. If \(\gamma\in\mathcal W_{n+1}\) and \(\operatorname{alt}_{n+1}(z\circ\gamma)=0\), then the signed multiplicity of each label is zero in \(D\). In particular \(Z_{\ord}(0,n+1)\le E_{2^n}(\delta)\).
\end{lemma}

\begin{proof}
For label \(i\) let \(c_i\in D\) be the sum of the signs of all leaves labelled \(i\). If any \(c_i\ne0\), choose the last leaf \(v\) in the interleaved order whose label \(j=\gamma(v)\) has \(c_j\ne0\). Every other label \(i\) with \(c_i\ne0\) has an occurrence before \(v\). Hence \(U_{ij}\ne0\) and \(z_i(j)=0\). At coordinate \(j\) the relation reads
\[
 0=\sum_i c_i z_i(j)=c_j z_j(j),
\]
contradicting the nonzero diagonal. Thus \(\operatorname{alt}_{n+1}(\delta\circ\gamma)=0\). The positive and negative leaves form two sets of size \(2^n\). Listing each in a fixed order identifies all such zero-sum labellings, without the clique restriction, with the collisions counted by \(E_{2^n}(\delta)\).
\end{proof}

\subsection{The basis moment and the choice of order}

The terminal energy still depends on the characteristic. A common upper bound comes from characteristic two, where the positions of a collision can be paired. We record the comparison for cyclic groups of possibly different orders, since the same argument will apply to group-valued tests.

\begin{lemma}[Basis moment]\label{lem:moment}
For each \(i\in I\), let \(g_i\ne0\) be an element of an abelian group \(G_i\). Let \(\eta_i\) have entry \(g_i\) at coordinate \(i\) of \(\prod_{j\in I}G_j\) and zero elsewhere. For every integer \(t\ge1\),
\[
 E_t(\eta)\le E_t(\delta_{\F_2})\le(2t-1)!!\,K^t.
\]
For fixed \(t\) the coefficient \((2t-1)!!\) is attained asymptotically as \(K\to\infty\) in characteristic two.
\end{lemma}

\begin{proof}
If \(g_i\) has finite order \(m_i\), choose \(\xi_i\) uniformly among the complex \(m_i\)-th roots of unity. For infinite order choose it uniformly on the unit circle. Make the choices independently. The expectation of \(\xi_i^a\), for \(a\in\Z\), is the indicator of \(a g_i=0\). Expansion therefore gives
\[
 E_t(\eta)=\mathbb E\left|\sum_{i\in I}\xi_i\right|^{2t}.
\]
Each \(\xi_i\) has mean zero. Conditional on a partial sum of modulus \(a\), the squared modulus after adding the next phase has the form \(a^2+1+2aX\), with \(X\in[-1,1]\) of mean zero. By convexity, its \(t\)-th moment is bounded by the average at the endpoints,
\[
 \tfrac12\bigl((a+1)^{2t}+(a-1)^{2t}\bigr)=
 \sum_{j=0}^t\binom{2t}{2j}a^{2j}.
\]
For a sum of independent uniform signs the same recursion is an equality. All coefficients are nonnegative. Induction on the number of summands, simultaneously for all moment orders (with zeroth moment \(1\)), bounds the phase moment by the sign moment. The latter equals \(E_t(\delta_{\F_2})\).

In characteristic two each label in a contributing tuple of length \(2t\) has even multiplicity. Its positions admit a pairing, and there are \((2t-1)!!\) pairings and \(K^t\) assignments of labels to their pairs. For \(K\ge t\), assigning a different label to each pair gives \((2t-1)!!\,K(K-1)\cdots(K-t+1)\) distinct tuples, which proves the last assertion.
\end{proof}

\begin{lemma}[Choosing a dyadic order]\label{lem:nine}
Suppose \(K,h\ge1\), \(A\ge0\), and \(K^t\le2^A B_t(h)\) for every power of two \(t\ge1\). With \(L=\log(h+1)\),
\[
 (\log K)^2\le9\max\{A,L\}L.
\]
\end{lemma}

\begin{proof}
The odd integers from \(1\) to \(2t-1\) have arithmetic mean \(t\), so \((2t-1)!!\le t^t\). The binomial expansion of \((h+1)^{2t}\) contains the term \(2t h^{2t-1}\). Hence
\[
 K^t\le 2^A\bigl(t h^{2t-1}\bigr)^t\le 2^A(h+1)^{2t^2},
 \qquad \log K\le A/t+2Lt.
\]
For \(A<L\), taking \(t=1\) gives \(0\le\log K\le A+2L<3L\). For \(A\ge L\), take the largest power of two \(t\le\sqrt{A/L}\), so \(Lt^2\le A<4Lt^2\). The two terms in the upper bound then satisfy
\[
 9AL-(A/t+2Lt)^2=\frac{(A-Lt^2)(4Lt^2-A)}{t^2}\ge0.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:master}]
Write \(t=2^n\). Every label is a one-leaf ordered clique, and the sign splitting in Lemma~\ref{lem:terminal} gives \(E_t(z)=Z_{\ord}(n+1,0)\). Apply Lemma~\ref{lem:merge} successively for block lengths \(1,2,\ldots,2^n\). The exponent of \(h\) is
\[
 \sum_{m=0}^n 2^{n-m}(2^m)^2=2^n(2^{n+1}-1)=\binom{2t}{2}.
\]
For example, at \(t=4\) the three joins contribute \(4,8,16\), accounting for all \(28\) pairs of leaves. Lemma~\ref{lem:terminal} now gives \(E_t(z)\le h^{\binom{2t}{2}}E_t(\delta)\). Appending the same arbitrary tuple of length \(t-k\) to both sides of a \(k\)-collision gives \(K^{t-k}E_k(z)\le E_t(z)\). This proves \eqref{eq:energy}, and Lemma~\ref{lem:moment} with \(g_i=1\) in the additive group of \(D\) gives the upper bound in \eqref{eq:moment}. Identical tuples supply its lower bound because every loop is marked. For \(U\) the all-ones matrix and \(z_i=\delta_i\), the two sides of \eqref{eq:energy} agree when \(k=t\).

If \(z_i=c-\phi(w_i)\), an equality of two \(k\)-term sums of the \(w_i\) gives one for the \(z_i\). Cauchy--Schwarz applied to the representation counts of the sums gives
\[
 K^{2k}\le |S_k(w)|E_k(w)\le |S_k(w)|E_k(z)\le |S_k(w)| B_t(h)K^k.
\]
Dividing by \(K^k\) proves \eqref{eq:affine}. For finite \(H\), take \(k=t\) and use \(|S_t(w)|\le|H|\) for each power of two. Lemma~\ref{lem:nine} gives \eqref{eq:nine}. Finally take \(H\) to be the row space of \(Z\), \(w_i=-z_i\), \(c=0\), and \(\phi\) the inclusion. Then \(|H|=|D|^{\rank_D Z}\). The diagonal and off-diagonal hypotheses are symmetric in \(U,Z\), so both bounds hold when both fields are finite.
\end{proof}

\begin{corollary}[Abelian test groups]\label{cor:group}
Let \(D\) be an abelian group and \(z_i\in D^I\) satisfy the same diagonal and off-diagonal conditions against \(U\) over \(F\). Use \(h_*=\rank_F U\) if \(\supp U\) is symmetric and \(h_*=(\rank_F U)^2\) in general. Then \(E_k(z)\le B_t(h_*)K^k\) for \(1\le k\le t\) and dyadic \(t\). If \(z_i=c-\phi(w_i)\) as in Theorem~\ref{thm:master}\textup{(ii)}, then \(K^k\le |S_k(w)|B_t(h_*)\). For finite \(H\), \eqref{eq:nine} holds with \(A=\log|H|\) and \(L=\log(h_*+1)\).
\end{corollary}

\begin{proof}
For symmetric support every two distinct labels in a terminal ordered clique are marked in both directions. On the coordinates used by the clique, the restricted rows of \(z\) are therefore diagonal. A terminal relation forces \(c_i z_i(i)=0\) for each label \(i\), where \(c_i\) is its signed integer multiplicity. Its labelling thus gives a collision of the coordinate vectors \(\eta_i\) with \(g_i=z_i(i)\) from Lemma~\ref{lem:moment}. The merge, padding, and sumset arguments use only the additive group of the rows and go through with this terminal estimate. For a general support replace \(U\) by the symmetric matrix \(U'_{ij}=U_{ij}U_{ji}\). Its diagonal is nonzero, its support is contained in that of \(U\), and multiplying rank factorizations entrywise gives \(\rank_F U'\le(\rank_F U)^2\).
\end{proof}

\section{Matching vectors and restricted intersections}\label{sec:apps}

\subsection{Detecting a residue modulo a prime power}

In a matching-vector family modulo \(2p^e\) with \(p\) an odd prime, every off-diagonal inner product divisible by \(p^e\) is odd. To exploit the parity test it remains to represent that divisibility condition by a matrix of controlled rank over \(\F_p\). Ordinary dot products over \(\F_p\) lose the higher base-\(p\) digits. A coefficient of \((1+X)^x\) retains the residue we need.

\begin{lemma}[Shifted Lucas indicator]\label{lem:lucas}
Let \(P=p^e\), with \(p\) prime and \(e\ge1\), and put \(s=P-1\). For a residue \(r\bmod P\), let \(b_r\in\{0,\ldots,P-1\}\) represent \(-r\). Then
\[
 \beta_{p,e,r}(x)=\binom{x+b_r+s}{s}\bmod p
   =\mathbf1_{\{x\equiv r\bmod P\}}\quad(x\in\N).
\]
\end{lemma}
\begin{proof}
In \(\F_p[X]\) one has \((1+X)^P=1+X^P\). The coefficient of \(X^s\) in \((1+X)^y\) therefore equals its coefficient in \((1+X)^{y\bmod P}\). This is \(1\) if \(y\bmod P=s\), and \(0\) for every smaller residue. Take \(y=x+b_r+s\).
\end{proof}

\begin{lemma}[Coefficient rank bound]\label{lem:box}
Let \(F\) be a field, \(d,s\ge0\), \(u_i,v_j\in\N^d\), and \(P_j\in F[X]\). The matrix
\[
 M_{ij}=[X^s]\bigl(P_j(X)(1+X)^{\langle u_i,v_j\rangle}\bigr)
\]
has rank at most \(\binom{d+s}{s}\) over \(F\). In particular the matrix with entries \(\beta_{p,e,r_j}(\langle u_i,v_j\rangle)\) has rank at most \(\binom{d+p^e-1}{p^e-1}\) over \(\F_p\), with arbitrary column residues \(r_j\).
\end{lemma}
\begin{proof}
For each column \(j\), put \(D_{j\ell}(X)=(1+X)^{v_{j\ell}}-1\), which is divisible by \(X\). Expand \((1+X)^{\langle u_i,v_j\rangle}=\prod_{\ell=1}^d(1+D_{j\ell}(X))^{u_{i\ell}}\). For \(\alpha\in\N^d\) write \(|\alpha|=\sum_\ell\alpha_\ell\). Taking the indicated coefficient gives
\[
 M_{ij}=\sum_{|\alpha|\le s}
 \left(\prod_{\ell=1}^d\binom{u_{i\ell}}{\alpha_\ell}\right)
 [X^s]\!\left(P_j(X)\prod_{\ell=1}^dD_{j\ell}(X)^{\alpha_\ell}\right).
\]
The omitted terms are divisible by \(X^{s+1}\). For each of the \(\binom{d+s}{s}\) indices \(\alpha\), the first factor depends only on \(i\) and the coefficient only on \(j\). For the last assertion take \(s=p^e-1\) and \(P_j(X)=(1+X)^{b_{r_j}+s}\).
\end{proof}

We use the widths
\[
 w_{\rm box}(d,p^e)=\binom{d+p^e-1}{p^e-1},\qquad
 w_{\rm prime}(d,p)=1+\binom{d+p-2}{p-1},
\]
with \(\binom ab=0\) for \(0\le a<b\). The second width is available for the zero residue at \(e=1\). Indeed \(1-\langle u_i,v_j\rangle^{p-1}\) over \(\F_p\) is its indicator, and the homogeneous term uses at most \(\binom{d+p-2}{p-1}\) monomials in the row coordinates. At \(d=0\) this term is zero.

\subsection{Matching-vector families}

\begin{theorem}\label{thm:mvf}
Let \(p,q\) be distinct primes, \(e\ge1\), and \(d\ge0\). In each part below let \(t\ge k\ge1\) with \(t\) a power of two.
\begin{enumerate}
\item Let \(p\) be odd. For an unrestricted matching-vector family in \((\Z/2p^e\Z)^d\) set \(w=w_{\rm box}(d,p^e)\), using \(w=w_{\rm prime}(d,p)\) when \(e=1\). With \(L=\log(w+1)\),
\begin{equation}
 K^k\le 2^d B_t(w),\qquad (\log K)^2\le 9\max\{d,L\}L.\label{eq:unrestricted}
\end{equation}
In particular, at modulus six,
\begin{equation}
 (\log K)^2\le18(d+1)\log(d+1).\label{eq:six}
\end{equation}
Uniformly for \(d\ge1\) and \(s=p^e-1\),
\begin{equation}
 \log K=O\!\left(\sqrt{ds\log(2+d/s)}+s\log(2+d/s)\right).\label{eq:growing}
\end{equation}
\item Let \(M_{ij}=\langle u_i,v_j\rangle\) for \(u_i,v_j\in\N^d\). For each \(j\) fix \(r_j\bmod p^e\), \(c_j\in\F_q\), and for each \(i\) fix \(a_i\in\F_q^\times\). Suppose
\begin{align*}
 M_{ii}&\equiv r_i\pmod {p^e}, & M_{ii}&\not\equiv a_i c_i\pmod q,\\
 i\ne j,\quad M_{ij}&\equiv r_j\pmod {p^e}
 &\Longrightarrow\quad M_{ij}&\equiv a_i c_j\pmod q.
\end{align*}
With \(w=w_{\rm box}(d,p^e)\) and \(L=\log(w+1)\), we have
\begin{equation}
 K^k\le q^d B_t(w),\qquad (\log K)^2\le9\max\{d\log q,L\}L.\label{eq:fibre}
\end{equation}
If \(e=1\) and every \(r_j=0\bmod p\), one may use \(w_{\rm prime}(d,p)\).
\item Let \(p,q\mid m\) and \(M_{ij}=\langle u_i,v_j\rangle\) for \(u_i,v_j\in(\Z/m\Z)^d\). Suppose there are \(\alpha_j\in\F_p\), \(c_j\in\F_q\) such that each \(M_{ii}\) avoids both \(\alpha_i\bmod p\) and \(c_i\bmod q\), while for each \(i\ne j\) at least one of
\[
 M_{ij}\equiv\alpha_j\pmod p,\qquad M_{ij}\equiv c_j\pmod q
\]
holds. Then \eqref{eq:fibre} holds with \(w=d+1\).
\end{enumerate}
\end{theorem}

\begin{proof}
For part~\textup{(ii)} take \(U_{ij}=\beta_{p,e,r_j}(M_{ij})\) over \(\F_p\). For the test in the other field put
\[
 w_i'=a_i^{-1}(u_i\bmod q)\in\F_q^d,\qquad
 \phi(w)_j=\langle w,v_j\bmod q\rangle,\qquad z_i=c-\phi(w_i').
\]
Here \(c=(c_j)_{j\in I}\). The diagonal satisfies \(U_{ii}=1\) and \(z_i(i)=c_i-a_i^{-1}M_{ii}\ne0\) in \(\F_q\). For \(i\ne j\), a nonzero \(U_{ij}\) gives \(M_{ij}=a_i c_j\) in \(\F_q\), so \(z_i(j)=0\). Lemma~\ref{lem:box} bounds the rank of \(U\). Theorem~\ref{thm:master}\textup{(ii)} with \(H=\F_q^d\) now gives \eqref{eq:fibre}. The Fermat indicator above gives the stated reduction in width.

For part~\textup{(i)} lift the coordinates to nonnegative integers and take \(q=2\), \(a_i=c_j=1\), \(r_j=0\) in part~\textup{(ii)}. An off-diagonal multiple of \(p^e\) must be odd since it is nonzero modulo \(2p^e\). This proves \eqref{eq:unrestricted}. At \(p=3,e=1\) the width is \(w=1+\binom{d+1}{2}=\sum_{j=0}^2\binom dj\le2^d\). For \(d\ge1\), \(w+1\le(d+1)^2\), so \(L\le2\log(d+1)\) and \(\max\{d,L\}\le d+1\). This proves \eqref{eq:six}. At \(d=0\) all products vanish and \(K=1\).

For arbitrary \(e\), the width in part~\textup{(i)} is at most \(\binom{d+s}{s}\le(\mathrm e(1+d/s))^s\). Thus \(L=O(s\log(2+d/s))\) with an absolute constant. Taking square roots in \eqref{eq:unrestricted} proves \eqref{eq:growing}. The same calculation in \eqref{eq:fibre} gives \(O(\sqrt{d(\log q)s\log(2+d/s)}+s\log(2+d/s))\) in part~\textup{(ii)}.

For part~\textup{(iii)} put \(U_{ij}=\alpha_j-(M_{ij}\bmod p)\) and \(z_i(j)=c_j-(M_{ij}\bmod q)\). The hypotheses give the diagonal and support conditions. The expansion \(U_{ij}=1\cdot\alpha_j+\sum_{\ell=1}^d(-u_{i\ell})v_{j\ell}\) over \(\F_p\) gives rank at most \(d+1\). For the affine representation take \(w_i'=u_i\bmod q\), the dot-product map \(\phi\) above, and \(H=\F_q^d\).
\end{proof}

For fixed \(p^e\), \eqref{eq:growing} gives \(\log K=O_{p^e}(\sqrt{d\log(2+d)})\). More generally \(p^e=o(d)\) gives \(\log K=o(d)\), since \(x\log(2+1/x)\to0\) as \(x\downarrow0\). If \(p^e\asymp d^{1-\varepsilon}\) with \(0<\varepsilon<1\) fixed, the two terms of \eqref{eq:growing} are \(O(d^{1-\varepsilon/2}\sqrt{\log d})\) and \(O(d^{1-\varepsilon}\log d)\), respectively. In particular \(\log K=o(d/\log d)\).

For an ordinary matching family modulo \(p^e q\), all diagonal residues are zero. Part~\textup{(ii)} allows the off-diagonal multiples of \(p^e\) to take one nonzero \(q\)-residue per column (take \(a_i=1\)), or to have residues factoring by their endpoints as \(a_ic_j\), with \(a_i,c_j\ne0\). In both cases the assertion holds for every \(e\). If a single global set \(S\) permits at most one multiple of \(p^e\), it can contain up to \((p^e-1)q+1\) nonzero residues. The columnwise condition permits different residues in different columns.

\paperpart{Canonical families.}
For \(m=pq\), the three nonzero CRT pairs with coordinates in \(\{0,1\}\) are \((1,0),(0,1),(1,1)\). The corresponding matching families satisfy part~\textup{(iii)} with \(\alpha_j=c_j=1\). At \(m=6\), let \(A,B\) be the unshifted binary and ternary inner-product tables and put \(a=\rank_{\F_2} A\), \(b=\rank_{\F_3} B\). Taking \(U=J-A\), with \(J\) the all-ones matrix, gives \(\rank_{\F_2} U\le a+1\). For the test rows \(z_i=\mathbf1-B_i\) take \(H\) to be the row space of \(B\), \(w_i=B_i\), and \(\phi\) the inclusion. Its size is \(3^b\). Exchanging the two tables in this affine argument gives
\[
 K^k\le\min\bigl\{3^b B_t(a+1),\;2^a B_t(b+1)\bigr\}.
\]
At \(m=511=7\cdot73\), Efremenko's three-query construction uses a three-monomial decoding polynomial for \(S=\{1,147,365\}\)~\cite[preprint, Example~3.7]{Efremenko2009}. These are the same three CRT pairs, so the family underlying that construction falls under part~\textup{(iii)}. The fourth inner-product residue is the diagonal zero. In the matching-vector code of block length \(m^d\), the decoding polynomial determines the number of queries~\cite{Efremenko2009,DGY2011}. The two-server private information retrieval construction of Dvir and Gopi further uses derivatives~\cite{DvirGopi2015}.

\subsection{Restricted intersections on the Boolean cube}

Suppose \(A_i,B_j\subseteq[n]\) and a column residue \(r_j\) is prescribed modulo \(2p^e\). Appending one coordinate to each incidence vector gives
\[
 \big\langle(\mathbf1_{A_i},1),(\mathbf1_{B_j},-r_j)\big\rangle
   =|A_i\cap B_j|-r_j.
\]
Thus the asymptotic size bound for the set pairs below already follows from the unrestricted matching-vector theorem in dimension \(n+1\). Working on the Boolean cube gives a smaller rank bound for the indicator itself. Write \(W(n,s)=\sum_{j=0}^s\binom nj\).

\begin{theorem}[Restricted intersections]\label{thm:sets}
Let \(p\) be an odd prime, \(e\ge1\), \(s=p^e-1\), and \(n\ge0\). Suppose that \(A_i,B_i\subseteq[n]\), \(r_i\in\N\), and
\[
 |A_i\cap B_i|\equiv r_i\pmod {2p^e},\qquad
 |A_i\cap B_j|\not\equiv r_j\pmod {2p^e}\quad(i\ne j).
\]
For dyadic \(t\ge k\ge1\), put \(W=W(n,s)\) and \(L=\log(W+1)\). Then
\[
 K^k\le 2^n B_t(W),\qquad
 (\log K)^2\le 9\max\{n,L\}L
 \le 9(n+1)\bigl(1+s\log(n+1)\bigr).
\]
In particular \(\log K=O_{p^e}(\sqrt{n\log(2+n)})\) for each fixed \(p^e\).
\end{theorem}

\begin{proof}
Use \(U_{ij}=\beta_{p,e,r_j}(|A_i\cap B_j|)\) over \(\F_p\) and \(z_i(j)=1+r_j-|A_i\cap B_j|\) over \(\F_2\). Both diagonals equal \(1\). If \(i\ne j\) and \(U_{ij}=1\), the intersection has residue \(r_j\bmod p^e\) and the opposite parity from \(r_j\). Hence \(z_i(j)=0\). For the affine representation use \(w_i=\mathbf1_{A_i}\in\F_2^n\), \(\phi(w)_j=\langle w,\mathbf1_{B_j}\rangle\), and \(c_j=1+r_j\bmod2\).

Put \(c'_j=b_{r_j}+s\) with \(b_{r_j}\) from Lemma~\ref{lem:lucas}. Vandermonde's identity, followed by counting the subsets of \(A_i\cap B_j\), gives the factorization
\begin{equation}
 \binom{|A_i\cap B_j|+c'_j}{s}
 =\sum_{\substack{T\subseteq[n]\\ |T|\le s}}
   \mathbf1_{T\subseteq A_i}\binom{c'_j}{s-|T|}\mathbf1_{T\subseteq B_j}.
 \label{eq:boolean}
\end{equation}
Reducing modulo \(p\) shows \(\rank_{\F_p}U\le W\). Theorem~\ref{thm:master}\textup{(ii)} gives the first two bounds. Finally \(W\le 2^n\), and \(W\le(n+1)^s\) by listing each subset in increasing order and padding to length \(s\) with zeroes. Thus \(L\le n+1\) and \(L\le1+s\log(n+1)\).
\end{proof}

\begin{proposition}[Exact rank on the Boolean cube]\label{prop:flag-sharp}
Let \(F\) be any field and let \(\mathcal L_{n,s}=\{T\subseteq[n]:|T|\le s\}\). The inclusion matrix \((\mathbf1_{T_j\subseteq T_i})_{i,j}\) of any family of distinct subsets has determinant \(1\). For every \(c\in\N\),
\[
 \rank_F\!\left(\binom{|T\cap T'|+c}{s}\right)_{T,T'\in\mathcal L_{n,s}}
 =\#\left\{T\in\mathcal L_{n,s}:\binom c{s-|T|}\ne0\textup{ in }F\right\}.
\]
In particular, for any prime \(p\) and \(e\ge1\), the matrix of
\(\beta_{p,e,0}(|A\cap B|)\) on the full cube \(A,B\subseteq[n]\) has rank exactly \(W(n,p^e-1)\) over \(\F_p\).
\end{proposition}

\begin{proof}
Order the sets by size. Their inclusion matrix is block lower triangular with identity diagonal blocks, proving the determinant assertion. On \(\mathcal L_{n,s}\) let \(V\) be this inclusion matrix. Formula~\eqref{eq:boolean} writes the shifted binomial matrix as
\(V\operatorname{diag}(\binom c{s-|T|})V^\top\).
Since \(V\) is invertible, the nonzero diagonal weights count the rank.

At residue zero take \(s=p^e-1\) and \(c=s\). All coefficients \(\binom sj\) are nonzero modulo \(p\) for \(0\le j\le s\). Indeed, in \(\F_p[X]\) one has \((1+X)^{s+1}=1+X^{s+1}\), so the coefficients of \((1+X)^s\) alternate starting with \(1\). The principal submatrix on \(\mathcal L_{n,s}\) therefore has rank \(W(n,s)\), and \eqref{eq:boolean} gives the same upper bound on the full cube.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Co-diagonal matrices}

For an \(N\times N\) matrix over a commutative ring, its \emph{factorization rank} is the smallest \(d\) for which it factors through \(d\) columns. We use \emph{co-diagonal} for a matrix with zero diagonal and all off-diagonal entries nonzero, as in Grolmusz~\cite{Grolmusz2000EJC}.

\begin{corollary}\label{cor:codiag}
A co-diagonal matrix of order \(N\ge1\) and factorization rank \(d\) over \(\Z/2p^e\Z\), with \(p\) an odd prime and \(e\ge1\), satisfies
\[
 (\log N)^2\le9\max\{d,L\}L,
 \qquad L=\log(w+1),
\]
where \(w\) is as in Theorem~\ref{thm:mvf}\textup{(i)}. For fixed \(p^e\) and \(N\ge3\),
\[
 d=\Omega_{p^e}\!\left(\frac{(\log N)^2}{\log\log N}\right).
\]
For fixed finite fields \(F,D\), every pair of \(N\times N\) matrices \(U,Z\) as in Theorem~\ref{thm:master} likewise satisfies
\[
 \max\{\rank_F U,\rank_D Z\}
 =\Omega_{F,D}\!\left(\frac{(\log N)^2}{\log\log N}\right)
 \qquad (N\ge3).
\]
\end{corollary}

\begin{proof}
A rank-\(d\) factorization of the co-diagonal matrix supplies two lists of vectors in dimension \(d\) forming an unrestricted matching family. Apply \eqref{eq:unrestricted}. For fixed \(p^e\) the width is polynomial in \(d\), so with \(X=\log N\) we have \(X^2\le C_{p^e}d\log(d+2)\) for \(d\ge1\). If \(d\ge X^2\) the asymptotic claim follows at once. Otherwise \(\log(d+2)\le2\log(X+2)\), giving \(d\ge X^2/(2C_{p^e}\log(X+2))\). For the two-field conclusion set \(d=\max\{\rank_F U,\rank_D Z\}\). In \eqref{eq:nine}, \(A\le d\log|D|\) and \(L\le\log(d+1)\), and the same inversion applies.
\end{proof}

A first lower bound for a co-diagonal matrix over \(\Z/m\Z\) follows just by counting rows. They are distinct and a rank-\(d\) factorization gives at most \(m^d\) choices, so \(d\ge\log_m N\). For the larger class of co-triangle matrices over \(\Z/6\Z\), Grolmusz's Ramsey reduction and an argument of Noga Alon give the rank lower bound \(\log N/(2\log\log N)-2\)~\cite[Theorems~5--6]{Grolmusz2000EJC}. For co-diagonal matrices and fixed \(m\), the matching-vector upper bound of~\cite{BDL2014,GGMT2026} yields \(d=\Omega_m(\log N\log\log N)\). Corollary~\ref{cor:codiag} improves the latter bound for \(m=2p^e\). For the matching-vector codes over these fixed moduli or canonical fixed \(pq\), as \(K\to\infty\) the same inversion gives \(d=\Omega_m((\log K)^2/\log\log K)\) in the block-length formula \(m^d\). Even at \(m=6\) there is a substantial gap between \eqref{eq:growing} and the construction of~\cite{Grolmusz2000}.

\section{Two obstructions to local collision arguments}\label{sec:witness}

The first example explains the single-residue hypothesis in the affine test of Theorem~\ref{thm:mvf}\textup{(ii)}. The second concerns a different way of using a collision, by reading integer counts at one of its participating labels.

\begin{proposition}\label{prop:witness}
\leavevmode
\begin{enumerate}
\item For each \(m\in\{12,15,30\}\) there is a symmetric unrestricted matching-vector family of four labels in \((\Z/m\Z)^3\) with \(u_0+u_1=u_2+u_3\). Every inner product is divisible by \(m/3\). The two pairs \(\{0,1\},\{2,3\}\) have inner product \(2\bmod3\), and the four cross pairs have inner product \(1\bmod3\).
\item There is a canonical family modulo \(6\) on twenty labels with binary marking matrix \(U\) and a \(0,1\) test table \(V\), where \(U_{ij}=\mathbf1_{\{M_{ij}=0\bmod2\}}\) and \(V_{ij}=\mathbf1_{\{M_{ij}=0\bmod3\}}\) for its inner-product table \(M\). The rows of \(V\) are independent over \(\F_2\). Ten distinct labels \(P_0,\ldots,P_4,N_0,\ldots,N_4\) satisfy \(U_{P_i,N_i}=U_{N_i,P_i}=1\) and
\[
 \sum_{i=0}^4 V_{P_i,j}=\sum_{i=0}^4 V_{N_i,j}\quad\text{in }\F_3
 \quad\text{for every column }j.
\]
In the integers the two totals are \(1\) and \(4\) at each \(P_j\), and \(4\) and \(1\) at each \(N_j\).
\end{enumerate}
\end{proposition}

\begin{proof}
For part~\textup{(i)} take \(u_i=(m/3)r_i\), where
\[
 r_0=(1,1,1),\quad r_1=(1,2,2),\quad
 r_2=(1,1,2),\quad r_3=(1,2,1).
\]
Already over the integers \(r_0+r_1=r_2+r_3=(2,3,3)\). Their Gram matrix modulo \(3\) has diagonal zero, value \(2\) on the two indicated pairs, and \(1\) on the cross pairs. Since \(m/3\) is coprime to \(3\), its square is \(1\bmod3\). Scaling therefore preserves these residues and makes every inner product divisible by \(m/3\). The diagonal vanishes modulo \(m\), and all four distinct labels take part in the two-sum collision. In particular, allowing both nonzero residues modulo \(3\) on this full divisibility clique defeats a terminal rule that would force every label to repeat.

For part~\textup{(ii)} index the first ten labels in the order \(P_0,\ldots,P_4,N_0,\ldots,N_4\) by \(0,\ldots,9\). Let \(J_5\) be the all-ones matrix and put
\[
 U_0=\begin{pmatrix}I_5&I_5\\I_5&I_5\end{pmatrix},\qquad
 C=\begin{pmatrix}I_5&J_5-I_5\\J_5-I_5&I_5\end{pmatrix}.
\]
Here \(U_0\) supplies both marks for each pair. In a \(P_i\) column of \(C\), the five \(P\)-rows contribute one \(1\) and the five \(N\)-rows contribute four. The counts are reversed in an \(N_i\) column.

Define a \(10\times10\) binary matrix \(W\) by its column supports. Column \(0\) has support \(\{0,6,7,8,9\}\). Column \(j\) has support \(\{j,5\}\) for \(1\le j\le4\), and \(\{j,0\}\) for \(5\le j\le9\). The nine columns of weight two are the edges of a spanning tree and span the even-weight subspace over \(\F_2\). Column \(0\) has odd weight, so \(W\) is invertible. Every column of \(W\) has equal \(P\)- and \(N\)-totals modulo \(3\).

Now set
\[
 U=\operatorname{diag}(U_0,I_{10}),\qquad
 V=\begin{pmatrix}C&W\\ W^{-1}(I_{10}+C)&I_{10}\end{pmatrix},
\]
computing the lower-left block over \(\F_2\) and using its \(0,1\) representatives. The Schur complement of the lower-right block is \(C-WW^{-1}(I_{10}+C)=I_{10}\) in \(\F_2\), so the twenty rows are independent there. The top ten rows give the stated ternary collision across all twenty columns. Entrywise \(U_{ij}V_{ij}=\mathbf1_{\{i=j\}}\), and both diagonals equal \(1\). It follows that
\(M_{ij}=3(1-U_{ij})+4(1-V_{ij})\bmod6\) has diagonal zero and off-diagonal entries in \(\{1,3,4\}\). Taking row vectors \(M_{i,*}\) and column vectors the standard basis realizes \(M\) as an inner-product table.
\end{proof}

In part~\textup{(ii)} every participating pivot detects equality modulo three, yet its integer counts differ by three. To describe the accompanying counts precisely, let \(z_i=V_{i,*}\) over \(\F_3\), \(R=\supp U\), and let \(\mu(g)\) be the number of pairs \((i,j)\) with \((j,i)\in R\) and \(z_i-z_j=g\). Ordered addition of \(k\) such differences gives \(Q_k(z,R)=\mu^{*k}(0)\), where \(*\) is convolution on the additive group of rows. Table~\ref{tab:counts} records the values from the companion computations. For the twenty-label example these give \(Q_4=185{,}070\) and \(Q_5=4{,}068{,}090\).

\begin{table}[htbp]
\centering\small
\caption{Normalized counts of directed marked collisions for four canonical modulo-\(6\) families. The labels in the first column identify the examples in the companion files.}\label{tab:counts}
\begin{tabular}{@{}lrrr@{}}
\toprule
Family & \(K\) & \(Q_4/K^4\) & \(Q_5/K^5\)\\
\midrule
Six-slot lift & \(18\) & \(1\) & \(1\)\\
Rooted tree & \(10\) & \(10{,}040/10^4\) & \(101{,}000/10^5\)\\
Tensor square & \(9\) & \(25{,}797/9^4\) & \(601{,}519/9^5\)\\
Proposition~\ref{prop:witness}\textup{(ii)} & \(20\) & \(185{,}070/20^4\) & \(4{,}068{,}090/20^5\)\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{7\baselineskip}
\section{Formalization and computation}\label{sec:verif}

The \href{https://github.com/zxcipo753/cross-char-dyadic-clique-merging/tree/5e08a02f9e1ce614e43a2e9bcc7fa8009da5a2e5}{version 1.0.1 archive} contains the Lean~4.35.0 proofs and the associated replay records. In the \href{https://github.com/zxcipo753/cross-char-dyadic-clique-merging/tree/5e08a02f9e1ce614e43a2e9bcc7fa8009da5a2e5/lean}{Lean sources}, \texttt{OrderedMerge}, \texttt{OrderedEnergy} and \texttt{ExactEnergy} develop the directed merge, triangular balance and the comparison \eqref{eq:energy} (declaration \texttt{Ordered.basisAll}). The same archive contains the prime-power and Boolean-cube rank factorizations, the affine covers, and the rounded integer-logarithm bounds with constants \(10\) and \(20\) (modulo six). The double-factorial moment estimate, the resulting constant \(9\) and its group variant, and the extensions to growing prime powers and endpoint factors at arbitrary \(e\) have their mathematical proofs in this paper.

The \href{https://github.com/zxcipo753/cross-char-dyadic-clique-merging/tree/5e08a02f9e1ce614e43a2e9bcc7fa8009da5a2e5/companion-mod6}{modulo-six companion} contains the Lean declarations for the structural properties in Proposition~\ref{prop:witness}\textup{(ii)}, including the ternary collision, the integer pivot totals and binary independence. The exact numerical counts in Table~\ref{tab:counts} come from the archived Python and C++ computations.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, posed the cross-characteristic matching-vector and restricted intersection problem, directed the proof strategy, and take responsibility for the content of the paper. AI assistants (Codex and Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}